\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Aff}{\operatorname{Aff}}
\newcommand{\E}{\mathbb E}
\title{Every cut has rank three, but memory grows:\\
Sharp classical simulation of a stationary qubit record}
\author{John Tripodo}
\date{22 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A single past--future cut is often used to estimate the memory of a stochastic process. We construct one fixed stationary qubit instrument for which every internal chronological cut has both ordinary and nonnegative rank exactly three, yet the classical memory required to generate a length-$N$ record grows without bound. Our main result is that exact generation requires and suffices with $\Theta(N^{1/3})$ hidden states, even with a free deterministic clock and arbitrary stochastic emission and update rules. As a complementary approximation theorem, the optimal width at any fixed whole-record total variation error $0<\varepsilon<1$ is $\Theta_\varepsilon((\log(N+2))^{1/3})$. The separation is caused by the incompatibility of cheap factorizations at successive cuts. An arithmetic polygon construction gives the upper bounds; a finite reverse-martingale estimate and a positive path partition sum give the lower bounds against arbitrary classical generators.
\end{abstract}
\section{Introduction}
How many classical states are needed to reproduce the outputs of a single qubit? If one inspects a record at one time cut, a nonnegative factorization answers how many latent labels can explain the joint distribution of the past and the future. But that calculation leaves a compatibility question: can the same labels be updated into labels at the next cut using genuine stochastic maps? This paper shows a sharp quantitative distinction. Three labels explain each cut separately; generating all cuts in sequence needs a growing width.

A standard separation between finite quantum and classical homogeneous realizations is known \cite{flw,fr,dn}. Likewise low ordinary tensor-train rank need not imply small nonnegative tensor-train rank \cite{gsp}. The phenomenon here is stronger in a different direction: even the \emph{nonnegative} rank of every consecutive bipartition is exactly three, the source is fixed and stationary as $N$ varies, the rival may change its transitions at every time, and approximation is assessed on the entire observed record rather than on a selected marginal.

\begin{center}
\setlength{\tabcolsep}{8pt}
\begin{tabular}{l|c}
\hline
Resource for the length-$N$ law & Exact order\\
\hline
Qubit dimension & $2$ (explicit source)\\
Nonnegative rank at every internal cut & $3$\\
Clocked classical width, exact & $N^{1/3}$\\
Clocked width, fixed whole-record error & $(\log(N+2))^{1/3}$\\
Homogeneous width, exact (written extension) & $N$\\
\hline
\end{tabular}
\end{center}
Here width means the maximum number of persistent labels (not bits or Shannon entropy). The corresponding classical bits under a fixed-length encoding are $\lceil\log_2 m\rceil$ for width $m$. In particular, the two clocked rates give $(1/3)\log_2 N+O(1)$ and $(1/3)\log_2\log(N+2)+O_\varepsilon(1)$ bits. No cost is charged for absolute time, but every record-dependent persistent label is counted.

\begin{figure}[t]
\centering
\[
 \boxed{\text{past }h}
 \ \longrightarrow\ \boxed{s_t\in[3]}\ 
 \longrightarrow\ \boxed{\text{future }w}
\]
\[
 \boxed{s_0}\ \xrightarrow{\ a_1\ }\ \boxed{s_1}
 \ \xrightarrow{\ a_2\ }\ \boxed{s_2}\ 
 \longrightarrow\ \cdots\ \xrightarrow{\ a_N\ }\ \boxed{s_N}
\]
\caption{A nonnegative cut factorization (top) need only supply a latent label $s_t$ for that cut. A stochastic sequential realization (bottom) must choose all label sets and nonnegative emission/update kernels compatibly. Our example admits the top factorization with three labels at every cut; the bottom realization necessarily grows in width.}
\label{fig:cuts}
\end{figure}
The exponent has a geometric explanation. A regular polygon with $m$ vertices can be expanded enough to absorb an irrational rotation for order $m^3$ updates, by choosing the polygon's mesh to nearly align with the rotation. Conversely, a packed collection of $O(m)$ rotations forces any $m$-label predictor to lose mean-square precision unless it can track about $m^2$ such groups. The factors multiply to $m^3$. Resets make long coherent stretches occur with exponentially small probability in their length, so an allowed fixed whole-record error replaces the relevant horizon by $\log N$; the lower argument must nevertheless recover a detectable difference over a long record without assuming the rival's tags are external independent controls.

\section{Model and result}

For a finite alphabet $\mathcal A$, a width-$m$ clocked classical generator has hidden labels in $\{1,\ldots,m\}$ and time-dependent kernels $K_t(s;a,s')\ge0$ satisfying $\sum_{a,s'}K_t(s;a,s')=1$ for every $t,s$. It can emit any tag in the record; there are no externally forced inputs. The initial hidden distribution is arbitrary, and the clock and kernels may depend on the specified horizon $N$, but not on the realized history except through the $m$ labels. Equivalently, the full hidden-emission path has probability $\pi(s_0)\prod_{t=1}^N K_t(s_{t-1};a_t,s_t)$. Fresh randomness is allowed; a persistent random seed or stored transcript influencing later outputs is itself memory and cannot be left outside the labels. Time-homogeneity means that all the $K_t$ are equal, but the homogeneous generator and its initial law may still depend on the horizon. The width $W_\varepsilon(N)$ is the least $m$ giving total variation distance at most $\varepsilon$ on $\mathcal A^N$, where $\TV(P,Q)=\frac12\sum|P-Q|$.

Fix $q\in(0,1)$ and an irrational $\alpha$ that is badly approximable: there is a fixed $\gamma\in(0,1/2]$ such that $\|\ell\alpha\|_{\mathbb R/\mathbb Z}\ge \gamma/\ell$ for every $\ell\ge1$. This is equivalent to bounded continued-fraction type. For a completely explicit example take $q=1/2$ and $\alpha=(\sqrt5-1)/2$; we verify the required inequality in Section~\ref{sec:upper}. Write $R$ for rotation through $2\pi\alpha$ in the equatorial Bloch plane; define $u_i=(\cos(2\pi i/12),\sin(2\pi i/12))$, $x_i=(2/5)u_i$ and $f_k(x)=(1-u_k\cdot x)/12$. The two ordinary outcomes $I,R$ have probability $q/2$ each and apply the associated unitary. A reset outcome $(k,i)$ has probability $(1-q)f_k(x)/12$ and prepares $x_i$. To verify that this is a genuine quantum instrument, write $\rho(x)=(I+x_1\sigma_x+x_2\sigma_y)/2$ for the density matrix of an equatorial Bloch vector. It is positive semidefinite for $\|x\|\le1$. Set $E_k=(I-u_{k,1}\sigma_x-u_{k,2}\sigma_y)/12$. Each $E_k$ is positive, their sum is $I$, and $\operatorname{tr}(E_k\rho(x))=f_k(x)$. On an arbitrary qubit density matrix the reset CP maps are
\[
 \mathcal M_{ki}(\rho)=\frac{1-q}{12}\operatorname{tr}(E_k\rho)\rho(x_i).
\]
The ordinary maps are $(q/2)\rho$ and $(q/2)U\rho U^\ast$, where $U=\exp(-\pi i\alpha\sigma_z)$. These are completely positive, and their sum with the reset maps is trace preserving. Since $\sum_i x_i=0$, the averaged reset produces the maximally mixed state and the unitaries fix that state. Thus the averaged channel fixes $I/2$. Summing each finite record law over its last symbol gives the previous length law by trace preservation; summing over its first symbol gives the same shorter law by invariance of $I/2$. The finite distributions consequently define a stationary process. Conditional on a prefix, the Bloch vector is $0$ before the first reset and otherwise is a rotation of the last preparation. Denote the finite distributions by $P_N$. They have full support: ordinary tags have probability $q/2>0$, and observed reset probabilities are positive because every reachable vector has norm at most $2/5$. The alphabet has two ordinary and $144$ reset symbols. For example, at $q=1/2$, label $u_0=(1,0)$, and consider the event of a reset with preparation $i=0$ (arbitrary $k$), then $I$, then a reset with readout $k=0$ (arbitrary $i$). The successive probabilities are $1/24$, $1/4$, and $1/40$, so this event has probability $1/3840$. Replacing the middle symbol by $R$ changes the last probability to $(1-(2/5)\cos(2\pi\alpha))/24$. Visible reset labels are part of the original record, not a hidden or externally supplied side channel.

\begin{theorem}
For every $N\ge2$ and $1\le t<N$, let $C_t$ have entries $C_t(h,w)=P_N(hw)$ for words $h$ of length $t$ and $w$ of length $N-t$. Both $\operatorname{rank}(C_t)$ and $\operatorname{rank}_+(C_t)$ equal three. As $N$ grows, for the fixed instrument,
\[
W_0(N)=\Theta(N^{1/3}),\qquad
W_\varepsilon(N)=\Theta_\varepsilon\!\left((\log(N+2))^{1/3}\right)
\quad (0<\varepsilon<1).
\]
\end{theorem}

At a cut, the future probability vector depends affinely on the present Bloch vector, and the associated linear map in $(a,x)$, where $a$ is mass, is injective: marginalize to the next symbol, sum over $i$ in each reset mark, and use the functions $a-u_k\cdot x$. The reachable $x_i$ occur at every positive cut and affinely span the plane, so ordinary rank is three. The triangle with circumradius $4/5$ centered at zero contains the reachable disk of radius $2/5$ (the inradius of an equilateral triangle is half its circumradius), and its vertices are physical states. For each past $h$, let $\lambda_j(h)$ be any convex coefficients for its conditional state in that triangle, and let $F_w(v_j)$ be the genuine future probability for the triangle vertex $v_j$. Then $C_t(h,w)=\sum_{j=1}^3 P(h)\lambda_j(h)F_w(v_j)$, giving the nonnegative rank-three factorization. It need not give a valid stochastic update between two neighboring cuts: the rotated triangle need not lie within itself.

\section{Clocked upper bounds}\label{sec:upper}

Let $P_v$ be the regular $v$-gon of unit circumradius, $v\ge5$, and set $h=2\pi/v$ and $\phi=h\|v\alpha\|$, with $\|\cdot\|$ denoting distance to the nearest integer here. After a mesh rotation, the residual rotation is $\pm\phi$, so the radial profile of the supporting chord gives
\[
 RP_v\subset c_v P_v,\qquad
 c_v=\frac{\cos(h/2-\phi)}{\cos(h/2)}
 \le 1+\frac{4\pi^2\|v\alpha\|}{v^2}.
\]
Indeed $\phi\le h/2$, and the derivative of cosine on this interval is bounded in modulus by $h/2$. The identity preserves or expands into the same containing polygon. For any positive integer $Q$, place the $Q+1$ fractional parts of $j\alpha$ ($0\le j\le Q$) into $Q$ intervals of length $1/Q$. Two fall in the same interval, yielding an integer $1\le v\le Q$ with $\|v\alpha\|\le1/Q$. The badly approximable inequality implies $v\ge\gamma Q$. Consequently $c_v-1\le4\pi^2/(\gamma^2Q^3)$. Choose $Q\ge5/\gamma$ and $Q^3\ge 8\pi^2 N/\gamma^2$, of order $N^{1/3}$. Then $c_v^N\le e^{1/2}<2$. For the explicit golden-ratio angle, let $\beta=(-1-\sqrt5)/2$ and $k$ be the nearest integer to $\ell\alpha$. The integer $(\ell\alpha-k)(\ell\beta-k)=k^2+k\ell-\ell^2$ is nonzero and $|\ell\beta-k|\le \sqrt5\ell+1/2<3\ell$. Thus $\|\ell\alpha\|\ge1/(3\ell)$, as required.

Use the vertices of $(1/2)c_v^tP_v$ as the states at cut $t$. They are all physical, and each polygon contains the disk of radius $2/5$ because $(1/2)\cos(\pi/5)>2/5$. On an ordinary tag, transport a vertex to a convex decomposition of its actual rotated or unchanged state in the next polygon. For a reset, use the current vertex's physical probabilities and transition to a convex decomposition of the prepared state. Initialize to a convex decomposition of $0$. All unnormalized update maps are linear in mass and Bloch vector. Induction on prefixes therefore proves exactness, with width $v$.

For approximation choose $L$ so $N q^L\le\varepsilon$. Use two copies of this dictionary, both with polygons of ages $0,\ldots,2L-1$, and clocks offset by $L$ modulo $2L$. Choose $v=O(L^{1/3})$ with $c_v^{2L}\le2$. At any reset, send the new preparation into the unique cohort whose age at the resulting cut is less than $L$. This choice is deterministic from the cut time. Initialize similarly at $0$. At ordinary tags the current cohort stays in place; if its age wraps, use any fallback physical state in the age-zero dictionary. A first ordinary wrap requires at least $L$ consecutive ordinary outcomes since initiation or reset. The cohort on every history before a first wrap is a deterministic function of that observed history, and the classical barycentric mixture equals the true conditional Bloch vector by induction. Thus the output laws agree at each such prefix; at the ordinary symbol causing wrap the emission probability is still exactly $q/2$. Coupling the next-symbol draws identically until this prefix-defined event gives total variation at most the probability of a run of $L$ ordinary symbols, at most $Nq^L$ by the union bound (each such run has probability $q^L$). The width is $2v$.

\section{A conditional lower bound}

Take an arbitrary rival of width $m$. Take $B=24m$. In a window of $H+2$ symbols, $H=BM$, retain windows with a first reset preparing a particular $x_0$ of norm $r=2/5$, followed by $M$ consecutive macros of length $B$, followed by any reset. Retain for each macro exactly the $B+1$ words $I^{B-j}R^j$, $0\le j\le B$. The selection event is called $A$:
\[
 \underbrace{\boxed{\text{reset to }x_0}}_{\text{one symbol}}
 \ \underbrace{\boxed{I^{B-j_1}R^{j_1}}\ \cdots\
 \boxed{I^{B-j_M}R^{j_M}}}_{M\text{ macros of length }B}
 \ \underbrace{\boxed{\text{reset/readout}}}_{\text{one symbol}} .
\]
Under the true law, conditional on any incoming past, its mass is
\[
 g=\frac{(1-q)^2}{12}\bigl((B+1)(q/2)^B\bigr)^M
 \ge \frac{(1-q)^2}{12}(q/2)^H .
\]
After selecting and erasing the opening measurement mark and terminal preparation index, the true macro rotations $J_t$ are independent uniform draws from $\{R^j:0\le j\le B\}$. Put $x_t=J_t x_{t-1}$, let $k$ be the terminal mark and write $Y=-u_k$. Since $\sum u_k=0$ and $\sum u_ku_k^\top=6I$, $\E[Y\mid x_M]=x_M/2$. Thus $\E[Y\cdot x_M]=r^2/2$.

The selected rival law, whenever its selector has positive mass, still has width $m$. To see this, collapse each chosen raw word to the product of its nonnegative emission matrices. The selector then restricts each slot separately. Conditioning on all restrictions multiplies each allowed macro kernel entry by the suffix survival probability at its destination and divides by the suffix survival probability at its source. These are stochastic rows on reachable labels; rows of zero mass are irrelevant. The opening mark may be summed out to obtain a new initial label law, and terminal symbols can be merged. No lower bound on the rival's selector mass is presumed.

\begin{lemma}[Unrestricted conditional obstruction]\label{lem:lower}
Let $m\ge1$ be the rival width, take $B=24m$, and let $M$ be the number of selected macros. If the selected law of the macro rotations and terminal mark is at total variation distance at most $\eta=1/800$ from the true selected law, then $M\le C_\gamma m^2$ for a finite constant $C_\gamma$ depending only on $\gamma$.
\end{lemma}
\begin{proof}
Work throughout under the selected rival law $Q$. Its hidden labels $S_t$ occur at the macro cuts and its emitted rotations are $J_t$. Define $x_t=J_t\cdots J_1x_0$ from the \emph{emitted} tags, and define the centers
\[
 z_t(S_t)=\E_Q[x_t\mid S_t],\qquad e_t=\E_Q\|z_t(S_t)\|^2.
\]
Set centers to zero on labels of probability zero. All $\|z_t\|\le r=2/5$. Conditional on $S_M$, the terminal mark and the previous rotations are independent. Hence
\[
 \E_Q[Y\cdot z_M]=\E_Q[Y\cdot x_M]
 \ge \tfrac12 r^2-2r\eta \ge 1/25.
\]
Cauchy--Schwarz and $\|Y\|=1$ give $e_M\ge1/625$. Conditional independence is also the reason that the predictor transported across a transition has the correct next posterior mean:
\begin{equation}\label{eq:mart}
 \E_Q[J_{t+1}z_t\mid S_{t+1}]=z_{t+1}.
\end{equation}
Indeed, $J_{t+1},S_{t+1}$ are conditionally independent of $x_t$ given $S_t$, so one may replace $x_t$ by $z_t$ inside the corresponding expectation. Orthogonality of rotations and expansion of the square yield
\begin{equation}\label{eq:energy}
 \E_Q\|J_{t+1}z_t-z_{t+1}\|^2=e_t-e_{t+1}.
\end{equation}
In particular, all $e_t\ge1/625$ and the total energy drop is at most $r^2$.

\medskip\noindent\textbf{A long interval with small drop.}
Let $K=10^6$ and put $h=m+10+\lceil(48m/\gamma)^2\rceil$. If $M<Kh$, the claimed bound already follows from $Kh\le K(12+(48/\gamma)^2)m^2$. Otherwise use the first $Kh$ macros and partition them into $K$ consecutive intervals of exactly $h$ macros. The total drop is at most $r^2$, so some interval $[i,j]$ of length $h$ has drop $\delta=e_i-e_j\le r^2/K$. For $i\le t\le j$ put
\[
 V_t=J_j\cdots J_{t+1} z_t,\quad
 \mathcal F_t=\sigma(S_t,\ldots,S_j,J_{t+1},\ldots,J_j).
\]
The fields decrease as $t$ increases. The variable $V_t$ is $\mathcal F_t$-measurable, and $\E_Q[V_t\mid\mathcal F_{t+1}]=V_{t+1}$ by (\ref{eq:mart}) and conditional independence of the suffix beyond $S_{t+1}$. In particular $V_j=z_j$ and $\E_Q\|V_i-V_j\|^2=\delta$.

For clarity, we use a finite first-exit estimate rather than invoking a maximal-inequality theorem. Let $a=1/\sqrt{5000}$. For each $s$ define the event that the first backward exit with $\|V_s-V_j\|\ge a$ occurs at $s$. These disjoint events are $\mathcal F_s$-measurable. Since $\E_Q[V_i\mid\mathcal F_s]=V_s$, conditional Jensen gives
\[
 a^2Q(\text{some exit})\le\E_Q\|V_i-V_j\|^2=\delta.
\]
Equation (\ref{eq:energy}) and Markov's inequality give $Q(\sum_{t=i}^{j-1}\|J_{t+1}z_t-z_{t+1}\|^2>a^2)\le\delta/a^2$. Also
\[
 Q(\|z_j\|\ge 2a)
 \ge\frac{1/625-4a^2}{r^2-4a^2}>\frac1{200}.
\]
Thus there is a set of paths of probability at least $1/400$ on which every center norm is at least $a$ and the sum of squared drifts is at most $a^2$: indeed $2\delta/a^2\le 1/400$. A word is called successful if \emph{there exists} a choice of labels along this interval with these properties. This depends only on the word and the fixed center lists. The ideal independent uniform macro rotations therefore assign successful words probability at least $1/400-\eta=1/800$. This is the only use of total variation after the witness estimate.

\medskip\noindent\textbf{No small predictor can track these words.}
At each cut keep eligible centers of norm at least $a$; there are at most $m$. Fix two eligible centers $z,w$ in consecutive lists. Write $D_J=\|w-Jz\|$ for a uniform draw of $J$ from the $B+1$ allowed rotations. On the circle of turns, the available angles have circular pairwise spacing at least $\gamma/B$ because $\|(j-j')\alpha\|\ge\gamma/|j-j'|$. If the set $\{J:D_J\le u\}$ is nonempty, select one member $J_*$; any other member obeys
\[
 2u\ge\|Jz-J_*z\|
 =2\|z\|\sin(\pi d_{\mathbb R/\mathbb Z}(J,J_*))
 \ge 4a\, d_{\mathbb R/\mathbb Z}(J,J_*).
\]
Here $d_{\mathbb R/\mathbb Z}$ is circular distance of the rotation angles measured in turns, and $\sin(\pi d)\ge2d$ for $0\le d\le1/2$. The eligible angles are therefore contained in an arc of length at most $u/a$ when $u<a$, and are bounded trivially by all $B+1$ angles otherwise. Spacing gives the uniform estimate
\[
 \Pr(D_J\le u)\le \frac1B+\frac{u}{a\gamma}\qquad (u\ge0).
\]
Take $\rho=a\gamma/(48m)$ and use the positive edge weight
\[
 F_J(z,w)=\frac1{1+D_J^2/\rho^2}.
\]
Separate $D_J\le\rho$ and the shells $2^k\rho<D_J\le2^{k+1}\rho$, $k\ge0$. Their weights are bounded respectively by $1$ and $4^{-k}$, so the preceding arc estimate and summation of geometric series give
\[
 \E F_J(z,w)
 \le\frac3B+\frac{5\rho}{a\gamma}.
\]
Summing over the at most $m$ possible next labels gives a row sum at most $1/8+5/48=11/48<1/4$.

For each word in the interval, form the positive partition sum $Z$ by summing the product of its edge weights over all eligible label paths; no positivity constraint relating the paths to rival probabilities is needed. Under the ideal word law the rotations are independent, so summing each future path in turn gives $\E Z\le m 4^{-h}$. On a successful word, there exists a path with $\sum D_J^2\le a^2$. The arithmetic--geometric mean inequality gives
\[
 \prod (1+D_J^2/\rho^2)
 \le (1+a^2/(h\rho^2))^h\le2^h
\]
whenever $h\ge(48m/\gamma)^2$. On such words $Z\ge2^{-h}$; thus success has probability at most $m2^{-h}$. If also $h\ge m+10$, this is less than $1/800$, a contradiction. Our chosen $h$ satisfies both conditions. Thus $M\ge Kh$ is impossible and
\[
 M<Kh\le K(12+(48/\gamma)^2)m^2.
\]
In particular $C_\gamma=10^6(12+(48/\gamma)^2)$ is valid. No constraint on the geometry, internal rank, or emitted-tag distribution of the rival has been imposed.
\end{proof}

\section{From a conditional obstruction to record width}

Under exact replay, the selected law matches whenever there is room for the window. With $M=\lfloor(N-2)/B\rfloor$, Lemma~\ref{lem:lower} gives $N\le B(M+1)+2=O(m^3)$, including the case $M=0$. This proves the exact lower bound.

For fixed-error replay, a horizon-dependent choice of a rare window is unnecessary. Write $C_\gamma=10^6(12+(48/\gamma)^2)$, which is a permissible constant in Lemma~\ref{lem:lower}, and fix $M=\lfloor C_\gamma m^2\rfloor+1$. The block length is $L=24mM+2\le (24C_\gamma+26)m^3$. Its true selector mass $g$ obeys
\[
 g\ge c\,r^{24mM}\ge c\,r^L,\qquad c=(1-q)^2/12,\quad r=q/2.
\]
After any common positive-probability past, the chosen rival law, if defined, has total variation greater than $\eta=1/800$ from the chosen true law. Its affinity is consequently at most $a_*=\sqrt{1-\eta^2}<1$, where $\Aff(P,Q)=\sum_x\sqrt{P(x)Q(x)}$ and $\TV\le\sqrt{1-\Aff^2}$. Let $g'$ be the rival's arbitrary selector mass. Splitting the block by selection and using Cauchy--Schwarz yields conditional affinity at most
\[
 \sqrt{gg'}\,a_*+\sqrt{(1-g)(1-g')}
 \le\sqrt{1-g(1-a_*^2)}\le 1-g\eta^2/2 .
\]
The same bound holds when $g'=0$. Projecting away the unused marks can only increase affinity, so the bound also holds for the full block. Expand the whole affinity by prefixes to iterate this uniform conditional estimate across $b=\lfloor N/L\rfloor$ complete blocks. Marginalizing the final partial block can only increase affinity. For $x=g\eta^2/2\in[0,1]$, $(1-x)^b\le(1+x)^{-b}\le(1+bx)^{-1}$ by Bernoulli's inequality. Hence even for $b=0$,
\[
 1-\TV(P_N,Q_N)\le \Aff(P_N,Q_N)\le \frac{1}{1+b\,g\eta^2/2}.
\]
If $\TV(P_N,Q_N)\le\varepsilon<1$, put $D=2\varepsilon/((1-\varepsilon)\eta^2)$. Then $bg\le D$. Since $N\le L(b+1)$, $g\le1$, and $L\ge1$, we have $(N+2)g\le L(D+3)$. Taking logarithms and using $\log y\le y$ for $y>0$ gives
\[
 \log(N+2)\le \log\!\left(\frac{L(D+3)}c\right)-L\log r
 \le (24C_\gamma+26)\left(\frac{D+3}c-\log r\right)m^3.
\]
The constants are finite for every fixed $0<\varepsilon<1$, $0<q<1$, and $\gamma>0$. This is the desired fixed-error lower bound for all horizons, without a delicate order of asymptotic limits.

\section{Homogeneous exact width (written extension)}

\begin{proposition}[Written proof]
For the source in Theorem~1, the exact homogeneous width is at least $N-1$ and at most $1+12(N+1)$.
\end{proposition}

A homogeneous counter generator records either the pre-reset state or the most recent preparation index and the number of $R$ tags since that reset (cap it at $N$). This gives the stated upper bound. For the lower, the true word series has a three-dimensional homogeneous linear realization in $(a,x)$. If a homogeneous width-$m$ generator agrees at length $N$, it agrees through length $N$ by marginalization. The difference series has a homogeneous linear realization of dimension at most $n=m+3$ via direct sum. For any homogeneous linear realization, the span of rows reached by words of length at most $t$ stabilizes forever when two consecutive spans agree. Its final span is therefore reached by $t=n-1$ (initial row zero is trivial). A terminal functional vanishing on words of lengths at most $n-1$ vanishes on every word. If $m\le N-2$, this would force agreement at every length and contradict the finite clocked lower. Thus $m\ge N-1$.

\section{Why three is the first possible cut rank}
There cannot be an exact local--global separation of this kind at ordinary cut rank two. The following elementary observation also explains why the distinction in our main theorem is inherently geometric.

\smallskip\noindent\textbf{Proposition.} If every internal chronological cut of a finite record distribution has ordinary rank at most two, there is an exact clocked stochastic generator of width at most two. In particular its minimal width equals the maximum nonnegative cut rank (taking the maximum with one for trivial records).

\begin{proof}
At a cut, normalize every positive-mass prefix row of the cut matrix to a conditional future distribution. These probability vectors lie in an affine subspace of dimension at most one: they lie in a linear space of dimension at most two, within the hyperplane where total mass is one. The convex hull is therefore a point or a segment, whose endpoints are actual conditional future distributions. Use those endpoints as the hidden labels at that cut, including a single trivial label at the initial and final cuts. From an endpoint and a possible next symbol, the conditional suffix distribution is an actual conditional distribution at the next cut; express it as a convex combination of the next endpoint pair. The transition probability for the symbol and next label is the symbol's conditional probability times this mixture weight. A zero-probability symbol has zero transition weight. Rows sum to one. Induction on prefixes recovers the exact probability of every record, with at most two labels per cut. Conversely any width-$m$ stochastic realization factors each cut through at most $m$ labels with nonnegative weights. If each internal cut has nonnegative rank one the normalized rows are all equal and the same construction uses one label; otherwise rank two is a lower bound. This proves the assertion.
\end{proof}

\section{Scope, earlier work and interpretation}
The construction belongs to the positive-realization tradition: a low-dimensional linear realization may require a considerably larger state space when positivity is required \cite{bf,farina,monras}. The examples of Fox--Rubin and Dharmadhikari--Nadkarni \cite{fr,dn} and their quantum realization by Fanizza--Lumbreras--Winter \cite[Theorems 1--2]{flw} give obstructions to finite homogeneous classical memory for explicit rotating quantum processes. The latter authors also derive a lower bound of order $(1-q_{\rm noise})^{-1/2}$ on the largest exact homogeneous realization dimension over the varying-angle depolarized family, conditional on each family member admitting a positive realization. Our $q$ is instead a fixed probability of an ordinary tag, and our variable is the number of symbols of one unchanged source. A homogeneous spectral obstruction does not by itself exclude a time-dependent sequence of smaller positive matrices. Monr\'as and Winter \cite[Section~2, Lemma~7 and Section~3, Example~3]{monras} already use irrational rotations and the invariant-cone obstruction to finite homogeneous positive realization of a qubit process (their completely positive example has $\gamma=1$ in their notation). The contribution here is not that rotational obstruction; it is the exact and fixed-error rates with a free clock despite the rank-three nonnegative cut factorizations.

Glasser et al.\ \cite[Propositions 4 and 6]{gsp} establish unbounded separations among ordinary, nonnegative and quantum tensor-network ranks. In particular Proposition 6 obtains its growing nonnegative train rank from a single cut whose nonnegative rank already grows. The cut matrices here never supply such a lower bound: all have nonnegative rank three. The distinction concerns compatibility of their separate nonnegative factorizations. More explicitly, a nonnegative tensor train for a normalized finite distribution can be converted to a stochastic generator on the same bond labels by backward row normalization: multiply each emitting transition by the total suffix weight from its destination and divide by that from its source, filling unreachable zero-weight rows arbitrarily. The inverse construction is immediate by multiplying the stochastic emission matrices. Thus the clocked width is also the least maximum bond dimension of an exact nonnegative tensor train in this temporal order.

The roots-of-unity and Farey geometry of homogeneous stochastic eigenvalues are classical \cite{jp}. A separate recent operational-memory framework for continuous-time quantum processes \cite{wang}, with freely timed interventions, uses system resets to isolate persistent simulator registers and bounds errors over chosen intervention tests in fixed physical time windows as tolerances vary. That is not the passive discrete growing-record experiment studied here.

Our bounds are for this tagged measure--prepare/rotation source and badly approximable angles. They do not prove the same exponent for all irrational angles, fixed-error homogeneous generators, an unknown or charged timing source, inaccessible reset labels, or other notions of simulation error. In particular, a competitor that is given the entire visible history as a free persistent register is not a finite-memory competitor in our model. The important point is a separation among cut rank, time-dependent stochastic width, and homogeneous width even within one fixed stationary process, not a general lower bound on classical memory from ordinary rank alone. The quantitative rates are the focus of this paper; no claim of exhaustive external priority is made.

\section*{Proof and reproducibility scope}
The original physical instrument, its record law, all-cut rank calculation, and both constructive upper bounds have been checked in Lean 4.36.0 with pinned Mathlib. The exact lower bound has also been checked for arbitrary normalized, time-dependent finite stochastic generators that match the actual length-$N$ record, with no assumed prefix equality or latent-state geometry. The fixed-error lower bound is also checked for the actual full length-$N$ raw record distribution and arbitrary stochastic kernels through the horizon. The selected-window obstruction, positive-prefix conditioning, repeated affinity bound, residual-tail projection and finite-rate arithmetic are joined without an independence assumption on the rival or an assumed block gap. Thus all three principal conclusions in Theorem~1 have machine-checked proofs for the original stationary qubit record. The optional homogeneous width statement remains a written proof. A protected Comparator run on the repaired source accepted both advertised endpoints in the default Lean kernel. A separate independent replay of the full solution export was accepted by both the bundled con-ron (verified mode) and NanoDa kernels. This direct replay is distinct from protected registry verification; no registry acceptance is claimed here.

For the explicit source $q=1/2$, $\alpha=(\sqrt5-1)/2$, the two unified Lean endpoints are
\begin{quote}\small\ttfamily
ClockworkHeadline.sharp\_clocked\_memory\\
ClockworkHeadline.physical\_record
\end{quote}
The first proves the simultaneous cut-rank, exact and fixed-error rate conclusions, and the second verifies the physical channel and record. The general bounded-type angle results have the following checked endpoint names:
\begin{quote}\small\ttfamily
all\_internal\_cut\_ranks\_three\\
exact\_upper\_cubic\_order\\
exact\_record\_cubic\_lower\\
fixed\_upper\_log\_order\\
fixed\_error\_actual\_lower
\end{quote}
The precise source-to-paper declaration list, immutable source revision, standard-axiom audit and independent replay are supplied with the formal package. Statistical conclusions do not depend on a numerical search or inaccessible raw data. AI systems assisted with mathematical derivation, formal proof development, exposition, and separate computational and kernel checks. These checks are not a claim of human verification.

\begin{samepage}\noindent\textbf{Exact formal-source identity.} The protected comparison tested the following source revision and original manifest:
\begin{quote}\small\ttfamily
Commit: 9df291306e058027332ac5087607d1b81a07d5ce\\
Manifest SHA-256:\\
88dc307e1e7e0e883f2cb1761a370b64b82797f314b52d7a9ca7f272f40e89fa\\
Challenge SHA-256:\\
ced7086e0cfb62919dde10d646d005fb06bcbb52d6cb3f5d2962d3691da06553
\end{quote}
The public standalone mirror contains the identical proof sources and configuration with refreshed documentation. Its immutable commit is \texttt{24be8b80ca7d7429cffa9b9f5d40c5e132951bcd}. All 74 mirror files were checked byte-for-byte against the approved release package. Registry processing is distinct from these local and protected checks.\end{samepage}


\begin{thebibliography}{99}
\bibitem{flw} M.~Fanizza, J.~Lumbreras, and A.~Winter, \emph{Quantum theory in finite dimension cannot explain every general process with finite memory}, \emph{Commun. Math. Phys.} (2024), doi:10.1007/s00220-023-04913-4; arXiv:2209.11225.
\bibitem{fr} M.~Fox and H.~Rubin, Functions of processes with Markovian states, \emph{Ann. Math. Statist.} 39 (1968), 938--946.
\bibitem{dn} S.~W.~Dharmadhikari and M.~G.~Nadkarni, Some regular and non-regular functions of finite Markov chains, \emph{Ann. Math. Statist.} 41 (1970), 207--213.
\bibitem{bf} L.~Benvenuti and L.~Farina, An example of how positivity may force realizations of `large' dimension, \emph{Systems Control Lett.} 36 (1999), 261--266.
\bibitem{farina} L.~Farina, On the existence of a positive realization, \emph{Systems Control Lett.} 28 (1996), 219--226.
\bibitem{monras} A.~Monr\'as and A.~Winter, Quantum learning of classical stochastic processes: the completely positive realization problem, \emph{J. Math. Phys.} 57 (2016), 015219.
\bibitem{gsp} I.~Glasser, R.~Sweke, N.~Pancotti, J.~Eisert, and J.~I.~Cirac, \emph{Expressive power of tensor-network factorizations for probabilistic modeling, with applications from hidden Markov models to quantum machine learning}, NeurIPS (2019), arXiv:1907.03741.
\bibitem{jp} C.~R.~Johnson and P.~Paparella, \emph{A matricial view of the Karpelevi\v{c} theorem}, Linear Algebra Appl. 520 (2017), 1--15.
\bibitem{wang} H.~Wang, \emph{Hidden Memory in Continuous-Time Quantum Processes}, arXiv:2612.24026v2 (18 December 2026).
\end{thebibliography}
\end{document}